\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{lake}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=lake,linkcolor=lake,citecolor=lake,pdfauthor={Daniel Cahill},pdftitle={Three valuation laws for binary Mahler products}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ai}{\par\medskip\noindent\textbf{Author and AI contributions.}
Daniel Cahill directed the research. OpenAI's ChatGPT developed the proofs, checked the arguments, drafted the manuscript and wrote the accompanying Lean proofs.}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\color{lake}\small\textsc{Mathematics}\hfill 30 December 2026}\par
\vspace{2pt}\hrule\vspace{14pt}
{\raggedright\LARGE\bfseries\color{ink}Three valuation laws for binary Mahler products\par}
\medskip\noindent{\large Daniel Cahill}\par\medskip

\begin{abstract}
We establish the two dyadic distance laws and the $3$-adic law in Han's Conjectures 2.1, 2.5 and 2.3. An exact nullspace over the localization at two isolates the extra valuation contributed by the linear perturbation. For the unshifted determinant the Schur complement changes the residue pairing by one. A separate cancellation argument gives a criterion valid at every prime.
\end{abstract}
\section{Statements}
For an integral polynomial $\rho$ with $\rho(0)=1$ write
\[
 G(x)=\prod_{k\ge0}\rho(x^{2^k})=\sum_{j\ge0}g_jx^j,\qquad
 H_n(F)=\det([x^{i+j}]F)_{0\le i,j<n}.
\]
All congruences are coefficientwise. For $r$ the least nonnegative residue of $j$ modulo $m$, put $d_m(j)=\min(r,m-r)$. We use $\nu_p(0)=+\infty$.

\begin{thm}\label{two}
Let $t,u\ge1$ be integers, $a,c$ odd integers and
\[
 \rho\equiv1+2^{t+u}ax+2^tcx^m\pmod{2^{t+u+1}}.
\]
For every $n\ge1$ the following hold.
\begin{enumerate}
\item For $m$ a power of two with $m\ge4$,
$\nu_2 H_n(G)=t(n-1)+u\min(d_m(n),d_m(n-1))$.
\item For $m=3$ or $m$ a power of two, including $1$,
$\nu_2 H_n((G-1)/x)=tn+u d_m(n)$.
\end{enumerate}
\end{thm}
\begin{thm}\label{prime}
Let $p$ be prime, let $a,b,c,d\in\Z$ satisfy $a+b+d\equiv0\pmod p$, and suppose
\[
 \rho\equiv1+p(ax+bx^2+cx^3+dx^4)\pmod{p^2}.
\]
Then $\nu_p H_n(G)=n-1$ for every $n\ge1$ if and only if $p\nmid cd$. In particular the law at three holds throughout the class $1+6x+6x^3+3x^4\bmod9$.
\end{thm}
The first two assertions are Parts A and C of the concluding conjectures in \cite{Han}. Han proves the 108 listed instances with $m=4$, $t=u=1$ in Part A. For $u=1$, Theorem C3 there covers the shifted law at distances at most one, including $m=2,3$. The last assertion answers Part A, Conjecture 2.3, where the cubic term lies outside the indicated A20a criterion. We use the elementary normalization of \cite[Lemma 9.1 of Part A]{Han} and recall the needed lacunary determinants, related to \cite{Bacher,Cigler}.

\section{Two unit minors}
Let $\ell_j$ indicate that $j+1$ is a power of two, $j\ge0$. For indices $0\le i,j<h$, set $P_h=(\ell_{i+j})$ and $Q_h=(\ell_{i+j+1})$.
\begin{lem}
Both determinants are $\pm1$ over $\Z$, including the empty determinant $1$.
\end{lem}
\begin{proof}
Write $p_h=\det P_h$, $q_h=\det Q_h$. The identities $\ell_{2i}=[i=0]$ and $\ell_{2i+1}=\ell_i$ give, after simultaneous parity grouping,
\[
 q_h=p_{\lceil h/2\rceil}q_{\lfloor h/2\rfloor},\quad
 p_{2k}=(-1)^kp_k^2,\quad p_{2k+1}=(-1)^kq_k^2.
\]
Indeed $Q_h$ becomes block diagonal. In $P_h$ the odd block vanishes and the even block has just the top left entry. For even size all assignments must cross between blocks. For odd size exactly the top left entry must be used within a block. Deleting its row and column leaves cross blocks $Q_k$ and its transpose, since the first even index is gone. Exchanging the column groups contributes $(-1)^{k^2}$. The values at sizes zero and one are one, so induction finishes the proof.
\end{proof}

\section{An exact nullspace calculation}
Set $\rho_0=1+2^tcx^m$ and use a superscript $0$ for its coefficients in the product. For $j>0$ put $h_j=g_j/2^t$, $h_j^0=g_j^0/2^t$. These are integers. Write
\[
 A(y)=\frac{\prod_{k\ge0}(1+2^tc y^{2^k})-1}{2^t y}=\sum_{j\ge0}A_j y^j.
\]
Then $h^0_j=0$ unless $m\mid j$, $h^0_{m(j+1)}=A_j$ and $A_j\equiv\ell_j\bmod 2$. Moreover
\[
 h_j=h_j^0+2^u d_j,\qquad d_j\equiv [j\text{ is a power of two}]\pmod 2 .
\]
Indeed, at any fixed degree only finitely many factors matter. Use $\rho-\rho_0=2^{t+u}(ax+2S)$ with $S(0)=0$. After division by $2^{t+u}$, terms changing two or more factors vanish modulo two. For one change, the remaining factors reduce to one. The identical single-factor calculation for $A$ uses oddness of $c$.

In the shifted case put $N=n$ and index from $0$ to $N-1$. In the unshifted case put $N=n-1$ and index from $1$ to $N$. Subtraction of $g_i$ times row zero from row $i>0$ in the latter case uses $g_0=1$. The determinant in either case is $2^{tN}\det M$, with
\[
 M_{ij}=\begin{cases}
 h_{i+j+1}&\text{shifted},\\
 h_{i+j}-2^t h_i h_j&\text{unshifted}.
 \end{cases}
\]
Write $M=M_0+2^u M_1$ by substituting $h^0$ for $h$ in $M_0$. The product correction to $M_1$ in the second case is exactly
$-2^t(h_i^0d_j+d_i h_j^0+2^ud_i d_j)$, hence even. Thus $\overline M_1$ indicates a power of two at $i+j+1$ or $i+j$, respectively.

Work over $\Z_{(2)}$, with bars denoting reduction modulo two. Write $N=mq+r$, $0\le r<m$, and use $i=\epsilon+a+mp$ with $\epsilon=0$ in the shifted case and $1$ otherwise, $0\le a<m$. Class $a$ has size $q+[a<r]$. In the unshifted case the multiples of $m$ form a separate class $a=m-1$ of size $q$. Its block is $(A_{p+k+1}-2^tA_pA_k)$ and reduces to $Q_q$. The correction in $M_0$ vanishes everywhere else.

The remaining classes pair only with $b=m-1-\epsilon-a$ by exact support. Their cross entries are $A_{p+k}$. A fixed class gives a unit determinant by $P_h$ at its size $h$, and so does a balanced pair of distinct classes by its two cross blocks. The larger classes in unequal pairs are exactly
\[
 0\le a<s,\qquad s=\min(r,m-\epsilon-r),
\]
since $a<r\le b$. In each such pair the cross block is $D=(A_{p+k})_{0\le p\le q,\ 0\le k<q}$. Rows $1,\ldots,q$ reduce to $Q_q$. Consequently there is a unique vector $v$ with $v_0=1$ and $D^tv=0$ over the localization, including $v=(1)$ when $q=0$. Replace the first basis vector of the larger class by $v$. This has determinant one and leaves a unit minor on the remaining cross coordinates. After permutation we obtain
\[
 U^t M_0 U=\operatorname{diag}(B,0_s)
\]
with $B,U$ invertible over the localization. This exact zero block permits division by arbitrary $2^u$ below.

Let $Z$ be the last principal block of $U^tM_1U$. For $a,b<s$,
\[
 \overline Z_{ab}=\sum_{p,k=0}^q \bar v_p\bar v_k
 [a+b+1+\epsilon+m(p+k)\text{ is a power of two}].
\]
For dyadic $m$ the offset $a+b+1+\epsilon$ lies strictly between zero and $m$ whenever $s>0$. Every power of two at least $m$ is divisible by $m$. Thus only $p=k=0$ contributes, giving $P_s$ or $Q_s$, respectively. For shifted $m=3$ we have $s\le1$. In the only nonempty case off-diagonal terms cancel in pairs and $1+6p$ is a power of two only for $p=0$. Again the determinant is odd.

Finally write the other perturbation blocks as $X,Y,Y^t$. Factoring the last $s$ rows gives
\[
 \det(U)^2\det M=2^{us}
 \det\begin{pmatrix} B+2^uX&2^uY\\Y^t&Z\end{pmatrix}.
\]
The remaining matrix is block triangular modulo two with unit diagonal determinants. Thus the valuation is $tN+us$. For $\epsilon=0$, $s=d_m(n)$, while for $\epsilon=1$ the minimum of the two consecutive distances is $\min(r,m-1-r)$. Empty blocks include $N=0$ and the shifted $m=1$ case. This proves Theorem~\ref{two}.

\section{Cancellation at a general prime}
Now use the hypotheses of Theorem~\ref{prime}. Put $L(x)=\sum_{k\ge0}x^{2^k}$. Modulo $p$, the coefficients of $(G-1)/p$ are those of
\[
 aL(x)+bL(x^2)+cL(x^3)+dL(x^4)
 \equiv -(b+d)x-dx^2+cL(x^3),
\]
by the same single-factor argument and $a+b+d\equiv0$. The row subtraction above with $N=n-1$ gives $H_n(G)/p^N$ integral and congruent to $\det M_N$ modulo $p$, where
\[
 (M_N)_{ij}=c[i+j=3\cdot2^k\text{ for some }k\ge0]-d[i+j=2],
 \quad 1\le i,j\le N .
\]
Write $N=3q+r$, $0\le r<3$. The multiples of three form a separate block $cQ_q$. The other two classes have sizes $q+[r\ge1],q+[r=2]$ and cross entries $c\ell_{i'+j'}$ for indices $3i'+1,3j'+2$. Their only possible same-class entry is $-d$ at $(1,1)$. For equal sizes that entry cannot occur in a nonzero permutation term, giving cross blocks $cP_q$ or $cP_{q+1}$. When $r=1$ it is forced, leaving $cQ_q$ and its transpose. Thus with $E_q=\det Q_q$,
\[
 \det M_N=E_q\begin{cases}
 (-1)^qc^{3q}&r=0,\\
 -d(-1)^qc^{3q}&r=1,\\
 (-1)^{q+1}c^{3q+2}&r=2.
 \end{cases}
\]
This is a unit modulo $p$ throughout if $p\nmid cd$. Conversely $N=1,2$ give $-d,-c^2$ respectively, proving necessity. Take $(p,a,b,c,d)=(3,2,0,2,1)$ for the asserted specialization.
\paragraph{Formal verification of Conjecture 2.3.}
The accompanying Lean proof establishes the specialization at three for the full polynomial class. It normalizes rows after the first before reduction, leaving the same lower minor. Here is the equivalent elimination used in the formal proof. The nonzero entries occur at sums in $\{2,3,6,12,\ldots\}$. For $N>0$ take the least such $L>N$, so $L\le2N$, and put $m=L-N-1$. In a kernel vector, columns $m<j\le L/2$ vanish by row $L-j$, whose only supported sum is $L$. Rows $i\le m$ cannot meet a supported sum at columns $j>L/2$, since $L/2<i+j<L$ there. Thus the leading square of size $m$ kills the initial coordinates by induction. Now each remaining column $j>L/2$ is forced by row $L-j$ as all smaller supported sums use columns already zero. The exceptional sum two when $L=3$ uses only column one. The base is the empty matrix. 

\section{Integral verification of the dyadic laws}
The Lean proofs of Theorem~\ref{two} use the same coefficient separation and residue pairing. We give their determinant argument here, as it avoids any localization. Index both matrices from zero, so that the supported sums are $i+j+1+\epsilon$. Put
\[
 U=\{j:j\bmod m<s\},\qquad
 V=\{i:m-s\le(i\bmod m)+\epsilon<m\},
\]
restricting both sets to the $N$ indices. These sets are disjoint, $|U|-|V|=s$, and whenever $m\mid i+j+1+\epsilon$ we have $i\in V$ if and only if $j\in U$. Indeed the first $r$ residues contain all $s$ residues of $U$ and none of $V$.

Multiply rows in $V$ by $2^u$, then divide columns in $U$ by $2^u$. The result is integral by exact support. With $A=\overline M_0$, $B=\overline M_1$ and $P_E$ denoting coordinate projection onto $E$, its reduction is
\[
 A+(I-P_V)BP_U.
\]
To see this also on the rows in $V$, observe that $A$ has no entries there outside columns $U$. The determinant of $M$ is $2^{us}$ times that of the new matrix.

The principal submatrix of $A$ left after deleting the first $s$ positions is invertible. Translate indices down by $s$ and put $k=m-2s-\epsilon$. The remaining length is $mq+(r-s)$, where $r-s$ is either zero or $k$. Residues $b<k$ pair with $k-1-b$, the others with $m+k-1-b$. Both partners have equal size, and the respective entries indicate powers of two at $p+l+1$ and $p+l+2$ in the two within-class indices $p,l$. Thus we have exactly the two unit minors above.

Suppose $x$ is in the kernel of the reduction and put $y=P_Ux$, $z=P_Vx$. The rows in $V$ give $Ay=0$, since $Ay=P_VAx$. If $m$ is dyadic, entries of $B$ between two indices in $U$ vanish as soon as either is at least $s$, by the same power-of-two argument as before. Hence $Az=P_UAx$ vanishes from position $s$ onward. As $z$ is zero in the first $s$ positions, the invertible principal submatrix forces $z=0$. Now the first $s$ equations reduce to the unit minor $P_s$ or $Q_s$ acting on the first $s$ entries of $y$, so these entries vanish.

For $m=3$ we have $\epsilon=0$ and $s\le1$. If $s=1$, multiply the kernel equation on the left by $y^t$. Symmetry, $Ay=0$ and $P_Vy=0$ give $y^tBy=0$. In characteristic two only the diagonal remains. Among $2i+1$ only the value at zero is a power of two, forcing $y_0=0$.

Thus in every case $y$ vanishes in the first $s$ positions. Applying the principal submatrix first to $Ay=0$ and then to $Ax=0$ gives $y=0$ and $x=0$. This proves the required exact order. All three original conjectures are formalized. The general-prime extension in Theorem~\ref{prime} is an ordinary proof.

\ai

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}